\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1.02in,top=.98in,bottom=.95in,headheight=16pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem,array}
\usepackage[unicode,colorlinks=true,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{162F42}
\definecolor{green}{HTML}{00625A}
\definecolor{slate}{HTML}{495F70}
\hypersetup{urlcolor=green,linkcolor=green,citecolor=green,
pdftitle={Maximal transcendence of Hodge flags and rigidity of individual periods},
pdfauthor={Christopher D. Long},
pdfsubject={Period fields and complex multiplication}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem*{linear}{Linear period test}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Qbar}{\overline{\mathbb Q}}

\newcommand{\dR}{\mathrm{dR}}

\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\trdeg}{trdeg}

\numberwithin{equation}{section}
\setlist{leftmargin=1.7em,topsep=.3em,itemsep=.35em,parsep=0pt}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\g}{\mathfrak g}
\newcommand{\PP}{\mathbb P}

\newcommand{\FF}{F^\bullet}

\title{\vspace{-1.6em}\bfseries\color{ink}Maximal transcendence of Hodge flags\\[3pt]and rigidity of individual periods}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove maximal transcendence of the Hodge filtration for smooth projective varieties over the algebraic numbers. Any finite selection of filtration steps is generic in its joint Mumford--Tate orbit. We compute intersections of the resulting fields, including after algebraic closure, and give a Dynkin diagram criterion for linear disjointness. A nonzero algebraic de Rham class with algebraic period ratios has isotypic CM rational support. We give a sharp bound on its multiplicity in terms of the field of ratios. The proof uses the linear period test of Hexagon 2612.11170v1, Proposition 5.2, which depends on OpenAI's comparison and orbit estimates.
\end{abstract}

\section{The full flag and its projections}

Fix $k=\Qbar\subset\C$. For a smooth projective variety $X/k$ and $n\geq0$, put
\[
 V=H^n(X(\C),\Q),\qquad D=H^n_{\dR}(X/k),\qquad
 c:V_\C\xrightarrow{\ \sim\ }D_\C .
\]
Write $F^p=c^{-1}((F^pD)_\C)$. A rational basis of $V$ gives Pl\"ucker coordinates for each $F^p$. Let $k(F^p)$ be generated over $k$ by their ratios with a fixed nonzero denominator. This field is independent of both choices. Use $k$ for a zero or full step. For a set $I$ of indices let $F_I=(F^p)_{p\in I}$ and let $k(F_I)$ be the compositum of their fields. Only finitely many steps matter.

\begin{linear}[{\cite[Proposition 5.2]{L}}]
Let $T$ be a pure tensor construction of weight zero from smooth projective cohomology over $k$, allowing finite direct sums of equal weight and Tate twists. For $u\in T_{\dR}(k)$ put $t=c_T^{-1}u$. A rational Betti covector annihilating $t$ annihilates the smallest rational Hodge substructure of $T_B$ whose complexification contains $t$.
\end{linear}

\paragraph{Comparison dependency.}
We apply \cite[Proposition 5.2]{L} in Lemma~\ref{propagate} below. The proof of that proposition uses the point case of OpenAI's loss estimate, flag states, comparison of transverse filtrations and arithmetic orbit estimate \cite[Lemma 5.1 and Theorems 5.2, 5.5, 6.1]{M}. The comparison in turn uses the adelic construction of \cite{A}. The stable-subspace argument in \cite[Lemma 5.1]{L} uses Frobenius purity \cite{Weil}. We rely on these preprint results as stated. We do not reprove the analytic construction or its arithmetic specialization. No moving-family descent or full comparison-torsor theorem is needed.

Let $G=\MT(V)$ be the smallest rational algebraic group containing the Hodge homomorphism. Write $\mu$ for the complex cocharacter acting as $z^p$ on $V^{p,n-p}$, and $\g^{a,-a}$ for the part of $\g_\C=\Lie(G)_\C$ shifting the first Hodge index by $a$. For a complex point $x$ on a $k$-variety, $Z_k(x)$ denotes its reduced Zariski closure over $k$.

\newpage\begin{theorem}[Maximal transcendence]\label{max}
For every $I$, with $P_I=\Stab_{G_\C}(F_I)$, one has
\begin{equation}\label{partial}
 Z_k(F_I)_\C=G_\C\cdot F_I\simeq G_\C/P_I,\qquad
 \trdeg_k k(F_I)=\dim G-\dim P_I.
\end{equation}
In particular the full filtration attains the maximum allowed by its Mumford--Tate group:
\begin{equation}\label{full}
 \boxed{\displaystyle
 \trdeg_k k(\FF)=\sum_{a<0}\dim_\C\g^{a,-a}
 =\frac{\dim G-\dim_\C\g^{0,0}}{2}.}
\end{equation}
The field in \eqref{partial} is purely transcendental over $k$. The orbit and field assertions hold jointly for selected steps on any finite list of such cohomology groups, with the joint Mumford--Tate group.
\end{theorem}

For example, a symplectic four-dimensional representation with full symplectic derived group and Hodge numbers $(1,1,1,1)$ in weight three gives three parameters each for $F^3$ and $F^2$, but only four together. In Section~\ref{fields} we show that these two fields have no common transcendental element, even after algebraic closure. Thus common elements alone can miss relations between the two fields.

\paragraph{Prior work.}
Kreutz \cite[Definition 1.5, Theorem 2.1 and Corollary 2.4]{K} proves full-flag maximality under the Grothendieck period conjecture for Andr\'e motives over $k$, with a reference there to Andr\'e \cite{An}. Projection already gives the corresponding partial-flag assertion under that input. Goel \cite[Theorem 1.5(2)]{Go} states a stronger comparison-orbit equality for algebraic pairs. Applying inverse comparison to algebraic de Rham flags gives another route to the orbit assertion. We make no priority claim for full-flag maximality or its projection. Our purpose is to derive them directly from a linear test and to analyze the fields of different projections and the periods of individual classes.

The zero-dimensional case goes back in weight one to Schneider and to Shiga--Wolfart and Cohen for abelian varieties, as reviewed in \cite[Theorem 2.3]{K} and \cite{Tr}. Tretkoff formulates the higher-weight questions in \cite[\S\S2, 6]{Tr} and treats the K3 case in \cite{K3}. The de Rham--Betti classes studied in \cite{KSV} impose a condition on a vector itself. Here an unknown complex scalar is allowed when testing its projective coordinates.

\section{From a rational linear relation to a full orbit}\label{orbit}

For a finite list $V_i$ use the joint group $G=\MT(\bigoplus_i V_i)$, with the Hodge homomorphism acting on each summand. It is connected since its rational identity component already contains the Hodge homomorphism. It is reductive since the faithful direct sum is semisimple by polarizability. The projections to the groups of sublists and of rational Hodge summands are surjective. Indeed the image is closed and contains the relevant homomorphism, and the reverse inclusion follows by taking the inverse image of the smaller group. The same argument permits adjoining $\Q(1)$. Every rational Hodge substructure in a tensor representation is stable under the joint group, by minimality applied to its stabilizer.

\begin{lemma}[Propagation of equations]\label{propagate}
Let $v_i=c_i^{-1}u_i$ with $0\ne u_i\in D_i$. Every multihomogeneous polynomial over $k$ in the Betti coordinates that vanishes at $(v_i)_i$ vanishes at $(gv_i)_i$ for every $g\in G(\C)$. This also holds for vectors in exterior powers obtained by comparison.
\end{lemma}
\begin{proof}
For multidegree $(d_i)$ put $A=\bigotimes_i V_i^{\otimes d_i}$, $b=\sum_i n_i d_i$ and $w=\bigotimes_i v_i^{\otimes d_i}$. Write the equation as $\sum_{j=1}^s a_j e_j(w)=0$ with $a_j\in k$ and rational tensor coordinates $e_j$. Use $T=\bigoplus_{j=1}^s(A\otimes A)(b)$. Choose the algebraic de Rham vector whose $j$th component is $a_j$ times the tensor square of $\bigotimes_i u_i^{\otimes d_i}$ times a fixed de Rham Tate generator. Its inverse comparison has components $a_j(w\otimes w)$ up to one common nonzero factor in a rational Tate basis. For each rational row $\lambda$ on $A$, the row with blocks $e_j\otimes\lambda$ annihilates this vector. The weight is $2b-2b=0$.

By the linear period test \cite[Proposition 5.2]{L} the row vanishes on the entire orbit under the group with Tate line adjoined. Lift $g$ to that group and cancel the nonzero Tate scalar. This gives
\[
               \left(\sum_j a_j e_j(gw)\right)\lambda(gw)=0 .
\]
Since $gw\ne0$, some rational coordinate is nonzero there. This proves the assertion. For exterior powers use the alternating inclusion into tensor powers and extend coordinates by the rational retraction given by wedging divided by the factorial. Both maps commute with comparison and with the group action.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{max}]
Choose an algebraic de Rham basis for each selected step and wedge it to give a Pl\"ucker representative. Lemma~\ref{propagate} applies simultaneously, including to repeated uses of the same cohomology group. Equations in a product of projective spaces are cut out by multihomogeneous equations, so $G_\C\cdot F_I\subset Z_k(F_I)_\C$.

For the other inclusion, conjugate the joint $\mu$ into the complexification of a maximal torus over $k$. The torus is split over $k$, hence the conjugated cocharacter $\mu_0$ is defined over $k$ by its integral exponents. Its weight filtrations give a tuple $x_0$ over $k$ conjugate to the entire tuple of flags by a \emph{single} group element. The stabilizer of the full tuple is
\[
 P(\mu_0)=\{g:\lim_{z\to0}\mu_0(z)g\mu_0(z)^{-1}\text{ exists in }G\}.
\]
Indeed in the faithful direct sum this condition eliminates exactly the blocks lowering the first index. The block diagonal limit is invertible, and $G$ is closed in the general linear group. This stabilizer is parabolic \cite[Chapter 21]{Mi}. The stabilizer of any subtuple contains it, so is also parabolic. The orbit of the selected part of $x_0$ is therefore projective, closed and defined over $k$. Its complexification contains $F_I$ and is the claimed orbit.

The residue field of the generic point of this $k$-orbit embeds into $\C$ by evaluation at $F_I$, with image precisely $k(F_I)$ by affine Pl\"ucker charts. The open opposite cell is an affine space over $k$. This proves the dimension and rationality assertions. For the full flag the stabilizer Lie algebra consists of the nonnegative grades. Conjugation interchanges opposite grades, giving \eqref{full}. Empty selections and zero cohomology give a point.
\end{proof}

\section{Intersections of fields of partial flags}\label{fields}

Keep the joint group and the conjugated full tuple $x_0$ from the proof. Work over $k$, omitting base change from the notation. Fix a Borel $B$ and maximal torus $T\subset B$ adapted to $\mu_0$ so that $B\subset P(\mu_0)$. Write $\Delta$ for the simple roots and $\Phi^+$ for the positive roots. Index a standard parabolic $P[A]$ by the simple roots $A$ \emph{omitted} from its Levi. Thus $P[\varnothing]=G$ and $P[\Delta]=B$. Set $P(\mu_0)=P[S]$.

For each selected step $i$ let $P[A_i]$ be its stabilizer at $x_0$. Thus $A_i\subset S$. For $A\subset S$ define $K_A$ to be the image of $k(G/P[A])$ in $\C$ by pullback to $G/P[S]$ and evaluation at the generic full tuple as in Theorem~\ref{max}. This definition includes intermediate quotients which need not themselves be specified by a selection of the original steps. Write $L^\alg$ for the algebraic closure of $L$ in $\C$.

\newpage\begin{theorem}[Fields and incidence]\label{inc}
We have $k(F_I)=K_{A(I)}$ for $A(I)=\bigcup_{i\in I} A_i$. For $A,D\subset S$,
\begin{align}
 K_AK_D&=K_{A\cup D},&
 K_A\cap K_D&=K_{A\cap D},&
 K_A^\alg\cap K_D^\alg&=K_{A\cap D}^\alg.\label{lattice}
\end{align}
Each inclusion $K_A\subset K_{A'}$ for $A\subset A'$ is purely transcendental. Put $r(A)=\trdeg_k K_A$. Then
\begin{equation}\label{count}
 r(A)=\#\{\beta\in\Phi^+:\supp(\beta)\cap A\ne\varnothing\}.
\end{equation}
The fields $K_A,K_D$ are linearly disjoint over $K_{A\cap D}$ exactly when no connected component of the Dynkin diagram after deletion of $A\cap D$ meets both $A\setminus D$ and $D\setminus A$.
\end{theorem}
\begin{proof}
We use the standard parabolic classification \cite[Theorem 21.91]{Mi}. The negative root space of $-\beta$ lies in $\Lie P[A]$ exactly when the simple-root support of $\beta$ misses $A$. This gives \eqref{count}. Intersecting two parabolics takes the union of their omitted sets. Generating a closed subgroup takes the intersection, since both parabolics contain $B$ and the generated group contains exactly the required negative simple root groups by minimality. In particular the stabilizer of a tuple uses the union.

For clarity about the fields, the diagonal orbit in $G/P[A]\times G/P[D]$ is isomorphic to $G/P[A\cup D]$. The stabilizer is the intersection, and the orbit is closed by projectivity. Its function field is generated by the restrictions from both factors, as is seen on affine charts. This gives the compositum formula, including the same assertion for any finite tuple. For the intersection, embed the function fields by pullback in $k(G)$. Here $k(G/P)=k(G)^P$ for right translations. Indeed the quotient has a section on the opposite cell, where this follows by taking invariant functions on the factor $P$. A common invariant is fixed by the group generated by the two parabolics and its closure, by the rational function identity for right translation. This proves the middle equality in \eqref{lattice}.

For $A\subset A'$ trivialize $G\to G/P[A]$ on the same cell. The fibre for the projection from $G/P[A']$ is $P[A]/P[A']$, a flag variety for the Levi of $P[A]$ since the unipotent radical lies in $P[A']$. Its opposite cell is rational. This proves pure transcendence of the extension. Now take $z$ algebraic over both fields. Its monic minimal polynomial over either stays irreducible over $K_{A\cup D}$ by pure transcendence. The two polynomials therefore coincide and their coefficients lie in the intersection just computed. This proves the last equality.

Write $C=A\cap D$. The deficit
\[
 r(A)+r(D)-r(A\cup D)-r(C)
\]
counts positive roots whose support misses $C$ and meets both differences. A root has connected support, and in each connected component of the remaining subsystem the highest root has full support. This proves the stated combinatorial test for zero deficit. Since both extensions over $K_C$ are purely transcendental, zero deficit is equivalent to algebraic independence of the combined lists of rational function generators over $K_C$, hence to linear disjointness.
\end{proof}

\begin{corollary}\label{rel}
The relative transcendence degree obtained by adjoining a new selection $J$ to $I$ counts the positive roots meeting $A(J)$ and missing $A(I)$. If it is zero, all the new Pl\"ucker ratios are already rational functions over $k$ of the old ones.
\end{corollary}
\begin{proof}
Subtract the two counts in \eqref{count} and use pure transcendence for nested fields.
\end{proof}

\paragraph{Two tests.}
With a polarization in weight $n$, $(F^p)^\perp=F^{n-p+1}$. The fields of these two steps coincide, so intersecting the \emph{index lists} would give the wrong field for distinct complementary steps.

\newpage\noindent In the four-dimensional case of Section~1, assume $G=\mathrm{GSp}_4$ in its standard representation, as in the group calculation of \cite[\S3.3.4]{K}. Then $F^3\subset F^2$ is a line in a Lagrangian plane. The two distinct maximal parabolics omit the two different nodes of $C_2$. The positive roots are $\alpha_1,\alpha_2,\alpha_1+\alpha_2,2\alpha_1+\alpha_2$ with $\alpha_1$ short. The counts are $3$ and $3$. Their union gives $4$ and the intersection gives $0$. In symplectic coordinates a dense cell consists of the graph of $M$ and the line $L$ given by
\[
 M=\begin{pmatrix}a&b\\b&c\end{pmatrix},
 \qquad L=[1:t:a+bt:b+ct].
\]
Here $a,b,c,t$ are algebraically independent by Theorem~\ref{max}. The fields $k(a,b,c)$ and $k(t,a+bt,b+ct)$ have algebraic closures intersecting in $k$, although the displayed incidence equations impose two dependencies. This calculation assumes the indicated group and makes no assertion of genericity for any particular fibre.

\section{The support of a single class}\label{single}

Return to one $V$ and $0\ne u\in D$, and put $v=c^{-1}u$. For $L=\Q$ or $k$ let $U_L(v)$ denote the smallest $L$-subspace of $V_L$ whose complexification contains $v$. Denote by $d_L(v)$ the dimension over $L$ of the span in $\C$ of the coordinates of $v$ in a rational Betti basis.

\begin{theorem}[Period spans]\label{span}
One has $\dim_L U_L(v)=d_L(v)$. The rational support $U_\Q(v)$ is a Hodge substructure. The algebraic support $U_k(v)$ is a $G_k$-submodule. In particular, if $V_k$ is irreducible for $G_k$, all coordinates of $v$ are linearly independent over $k$.
\end{theorem}
\begin{proof}
The annihilator of $U_L(v)$ is the kernel of the evaluation map $V_L^\vee\to\C$ at $v$, proving the dimension formula. Every row in this kernel kills the entire orbit by Lemma~\ref{propagate}. To pass from the orbit of one vector to stability of the entire support, write the tautological matrix of $G$ as $\sum_j A_j f_j$ with rational matrices $A_j$ and $\Q$-linearly independent regular functions $f_j\in\Q[G]$, by expanding its entries in a basis of their span. For each annihilating row $\ell$,
\[
             \sum_j \ell(A_jv)f_j=0\qquad\text{in }\C[G].
\]
The $f_j$ remain independent after scalar extension, so each $L$-row $\ell A_j$ kills $v$, hence kills $U_L(v)$. Thus all $A_j$ preserve the support. This gives group stability over either field and Hodge stability over $\Q$.
\end{proof}

\begin{theorem}[Single-class rigidity]\label{rigid}
Suppose $d_k(v)=1$, equivalently $[v]\in\PP(V_k)$. Then $v$ belongs to one Hodge summand, and $U=U_\Q(v)$ is isomorphic to $W^{\oplus m}$ for a simple CM Hodge structure $W$. Let $K=\Q([v])$ be the number field generated by the coordinate ratios. The character $\chi$ on the line for $\MT(U)_k$ has field of definition $E\subset K$. Then
\begin{equation}\label{degree}
 [E:\Q]=\dim_\Q W,\qquad
 d_\Q(v)=m[E:\Q],\qquad [K:E]\ge m.
\end{equation}
More precisely, normalize one coordinate to $1$. The rational span of all normalized coordinates is an $E$-subspace of $K$ of dimension $m$. If $m=1$, then $K=E$.
\end{theorem}
\begin{proof}
By Theorem~\ref{span} the algebraic support is a stable line. Restriction of its character to the Hodge torus gives one Hodge type. Let $v_0$ be the normalized vector. The $k$-span of all Galois conjugates of $v_0$ descends to $\Q$ and equals $U\otimes_\Q k$ by minimality. Every conjugate line is stable because $G$ is rational. Selecting a basis from these lines diagonalizes the image of $G$ on $U$, which is $\MT(U)$. This connected group is a torus.

Over $k$ the characters occurring in $U$ form precisely the Galois orbit of $\chi$. Its stabilizer contains $\operatorname{Gal}(k/K)$ because that group fixes $v_0$, so its fixed field $E$ lies in $K$. To see the multiplicity assertion directly, on each weight space of character $\sigma\chi$ let $a\in E$ act by $\sigma(a)$. These operators descend to $\Q$ by equivariance and define an $E$-vector space structure on $U$. The torus acts by scalars on each embedding component. Thus every one-dimensional $E$-subspace of $U$ viewed over $\Q$ is a subrepresentation, and is simple since the distinct characters on it form one transitive orbit. An $E$-basis splits $U$ into $m$ isomorphic such representations. This proves the first two equalities.

For a rational row $\ell$ on $U$ and $a\in E$, write $M_a$ for this rational endomorphism. Then
$\ell(M_a v_0)=a\ell(v_0)$. All rational rows on $U$ extend to $V$. Thus the span of the normalized coordinates is closed under $E$, has the asserted dimension and contains $1$. It lies in $K$ and generates $K$ as a field. This proves the inequality and the last assertion.
\end{proof}

\begin{corollary}[Which extensions occur?]\label{realize}
Suppose a class in degree $n>0$ on a connected $X$ realizes $m=1$ in Theorem~\ref{rigid}. For any $s\ge2$, every finite extension $K/E$ in $k$ of degree at least $s$ occurs with multiplicity $s$ and the same simple constituent on $X^s$.
\end{corollary}
\begin{proof}
Take a primitive element $\theta$ of $K/E$ and the sum of the pullbacks of the original de Rham class by the $s$ projections, with coefficients $1,\theta,\ldots,\theta^{s-1}$. These pullbacks lie in independent rational copies by K\"unneth. After normalization the coordinates span $\sum_{j=0}^{s-1}\theta^j E$ over $\Q$ by Theorem~\ref{rigid}. They generate $K$ and their span has dimension $s[E:\Q]$, so the rational support fills $W^{\oplus s}$. One can start, for instance, with the divisor class on $\PP^1$.
\end{proof}

\section{CM criteria and the limits of the converses}

\begin{corollary}[Filtrations and extreme lines]\label{sch}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $V$ is of CM type if and only if $\FF$ is defined over $k$ in Betti coordinates. It suffices to test the steps $p>n/2$. In particular, in weight two only $F^2$ is needed.
\item Suppose $\dim V^{n,0}=1$. Let $U$ be the smallest rational Hodge substructure with $V^{n,0}\subset U_\C$. For any $0\ne u\in F^nD$, the period ratios of $u$ are algebraic if and only if $U$ is of CM type. In this case $U$ is simple and the degree of the ratio field is $\dim_\Q U$.
\end{enumerate}
\end{corollary}
\begin{proof}
By \eqref{full} algebraicity forces all nonzero Lie grades to vanish. Equivalently $\mu$ centralizes the connected group $G_\C$. So does the conjugate cocharacter. The real Hodge homomorphism therefore factors through the rational centre of $G$ and minimality forces $G$ to be commutative, hence a torus. Conversely a torus splits over $k$ and every Hodge summand is a sum of its character spaces, hence defined over $k$. Orthogonal complements for a rational polarization give the shorter test.

In (ii) the rational support equals $U$ by Theorem~\ref{span}. Semisimplicity and the single top dimension imply that $U$ is simple: in any simple decomposition exactly one summand contains the top line. Apply Theorem~\ref{rigid} with $m=1$. Conversely, for CM $U$ its top line is defined over $k$ by the same splitting argument. This direction uses no de Rham realization of the projector onto $U$.
\end{proof}

Thus the implications of Expectations 1 and 2 in \cite[\S2]{Tr} follow degree by degree. For a Calabi--Yau variety the top line is primitive, so $U$ in (ii) lies in primitive cohomology and is Tretkoff's $T(X)$. This gives Expectation 4 of \cite[\S6]{Tr}. The assertion concerns $T(X)$ only. Expectation 3 asks about CM of a larger structure.

\newpage\paragraph{A rational extreme plane.}
If $n>0$ and $U_\C=V^{n,0}\oplus V^{0,n}$ with both lines one-dimensional, write the first line as $\C(e+\tau f)$ in a rational basis. Since the two lines are conjugate and distinct, $\tau$ is nonreal. The corollary forces an algebraic $\tau$ to be imaginary quadratic. Conversely if $\tau^2=a+b\tau$ with $a,b\in\Q$, the rational matrix with rows $(0,1)$ and $(a,b)$ preserves both lines. Its centralizer is a torus containing the Hodge homomorphism. Thus the plane is CM. In even weight a symmetric polarization already gives a rational quadratic equation by isotropy of the top line. In odd weight compare the specific threefold calculation in \cite[Proposition 8.5]{I}. For a rational linear projection nonzero on this plane the projective field is $\Q$ in rank one and $\Q(\tau)$ in rank two, by a rational left inverse in the latter case. This distinction matters for special coordinates in \cite[Conjecture 8.2.1]{Mo}.

\paragraph{Why a character matters.}
On $X=E_1\times E_2$ take elliptic curves with $j$-invariants $1728$ and $0$, respectively. Set $W=H^1(E_1)\otimes H^1(E_2)\subset H^2(X)$ in Betti cohomology. The two commuting CM actions give the field $\Q(i,\sqrt{-3})$ on $W$, which has dimension one over that field. The actions come from algebraic endomorphisms over $k$, so both realizations split into corresponding eigenlines over $k$. The four Betti lines are permuted transitively by Galois. Each is preserved by $\MT(W)$, which commutes with the actions. The character on the $(2,0)$ line occurs once. By transitivity all four characters occur once, so $W$ is simple over $\Q$ and of CM type.

Take nonzero algebraic de Rham eigenvectors on the two lines corresponding to type $(1,1)$ and add them. Their inverse comparisons are nonzero on distinct characters. The rational support of the sum is $W$ by Theorem~\ref{span} and simplicity. Its algebraic support is precisely the sum of the two eigenlines, since a torus-stable subspace containing the vector contains its character components. Thus $d_k(v)=2$ and the ratios are not all algebraic. Either eigenvector alone has $d_k=1$ with the same rational support. This also shows why a single $(p,p)$ vector with algebraic ratios need not have support consisting of rational Hodge classes.

\paragraph{Why the upper bound needs care.}
The upper bound for flags comes from the Hodge cocharacter. For a general vector, knowing that a group acts over $k$ does not imply that its orbit through the vector descends to $k$. For instance the scalar torus fixes every line in $\PP^1$, including $[1:\xi]$ for $\xi$ transcendental. This example concerns group actions alone.

\paragraph{What a stronger input would add.}
For one $V$, assume additionally the comparison-orbit equality $Z_k(c)_\C=cG_\C$ stated in \cite[Theorem 1.5(2)]{Go}. The $k$-morphism $b\mapsto[b^{-1}u]$ on the scheme of isomorphisms sends this closure densely into $Z_k([v])$ by genericity. Its complex image is $G_\C[v]$. Consequently the transcendence degree of the ratios is the dimension of this orbit, and algebraicity is equivalent to invariance of the line. For arbitrary classes Lemma~\ref{propagate} alone gives the lower bound. For Hodge flags the closed orbit has the independent $k$-model constructed in Section~\ref{orbit}, which is why equality there needs no additional input.

\paragraph{Provenance.}
Christopher D. Long directed this work. OpenAI ChatGPT and Codex assisted with the proofs, source checks and tests and generated most of the text. The finite computations test examples and root systems. The comparison theorems are cited inputs.

\end{document}